\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={The memory of Bayesian prediction},
pdfsubject={A smoothness hierarchy for streaming posterior forecasts}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}

\newcommand{\ud}{\mathrm{d}}

\hypersetup{pdfauthor={Kunal Tyagi}}
\begin{document}

\newcommand{\sig}{\sigma}
\newcommand{\pos}[1]{(#1)_+}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries The memory of Bayesian prediction\par}
\vspace{.5em}
{\large A smoothness hierarchy for one unknown neural parameter\par}
\vspace{.5em}
{\small 1 January 2027}
\par\medskip{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}
\end{center}
\begin{abstract}
How many bits about a stream must survive if a learner will have to predict one further binary observation as the Bayesian posterior would? For every positive integer $r$ we exhibit a fixed network with a single scalar parameter, a uniform prior and activation $z\mapsto(z_+)^r$. On streams of $n$ binary observations the worst-case memory at constant accuracy is $n^{1/(r+1)}$ bits up to logarithmic factors. The lower bound allows randomization and unlimited processing, requires just one final forecast and holds with every observed label equal to one. The upper bound predicts throughout the stream. It charges each nonsmooth approximation only to the portion of the parameter interval where a knot occurs. A continuation with two equally weighted regions turns that local approximation question into a lower bound for a single normalized probability. We also give matching powers in a range of shrinking tolerances. Fixed tanh networks on compact parameter boxes instead permit polylogarithmic memory. The comparison concerns accuracy on every stream, including histories of very small model probability.
\end{abstract}

\section{One question after the observations}

A posterior is a distribution over hypotheses. The next prediction may ask for only a single expectation under that distribution. It is tempting to store a few features of the posterior that determine the expectations of interest. The challenge is that more observations can arrive before the question is known. Those observations can select a region that seemed unimportant when the summary was written.

We study the memory cost of this effect with a single continuous parameter. Let $\theta$ have the uniform prior on $[0,1]$. Fix an integer $r\ge1$, a constant width $J$ and rational constants $w_j$. Use the binary observation model
\begin{equation}\label{e:model}
  f_\theta(x)=\sum_{j=1}^J w_j(\theta+x_j)_+^r,\qquad
  p_\theta(x)=\sig(f_\theta(x)),\qquad
  \sig(z)=(1+e^{-z})^{-1}
\end{equation}
for $x\in[-1,0]^J$. The bias is shared by every unit. The readout, architecture and prior stay fixed as the sample size grows. A context $D=((x_t,y_t))_{t=1}^n$ determines a conditional likelihood $L_D(\theta)=\prod_t p_\theta(x_t)^{y_t}(1-p_\theta(x_t))^{1-y_t}$. Our target at a new input $x$ is
\begin{equation}\label{e:query}
 \Pi_D(x)=\frac{\int_0^1 p_\theta(x)L_D(\theta)\,\ud\theta}
                   {\int_0^1 L_D(\theta)\,\ud\theta}.
\end{equation}
We condition on the observed covariates. No stochastic model for covariate selection enters this definition.

\smallhead{Space model.}
A one-pass algorithm retains a state of at most $s$ bits. Past outputs cannot be reread except through that state. We charge scratch space as well for upper bounds. The algorithm may know the maximum length $n$ and accuracy $\eps$ in advance. Each coordinate is a rational of $O_r(\log(n+2))$ bits with a sufficiently large constant. The guarantee is absolute error at most $\eps$ with probability at least $2/3$ on each fixed legal stream and query. Randomness is independent of the data. The lower bound allows arbitrary computation between updates.
 
\begin{theorem}[Forecasting hierarchy]\label{t:main}
For every fixed $r\ge1$ the following statements hold.
\begin{enumerate}
 \item For any fixed model \eqref{e:model} and $0<\eps\le1/20$, there is a deterministic streaming algorithm producing \eqref{e:query} within $\eps$ at every prefix, using at most
 \[
 C\,(n/\eps)^{1/(r+1)}\log((n+2)/\eps)
 \]
 bits of retained state. The bit work per update or query is $O((n/\eps)^{1/(r+1)}\log^C((n+2)/\eps))$, including temporary space. It suffices to specify the tolerance by its dyadic order. The constant can depend on the fixed model.
 \item For a specific model with $J=3r+5$, even a single final query at accuracy $1/20$ requires $\Omega_r(n^{1/(r+1)})$ bits. This holds on all-one label streams and for a final query input fixed before any observations.
 \item For this same model there are $c_r,C_r'>0$ such that for all sufficiently large $n$ and
 \[
 C_r' n^{-1/r}(\log(2n))^{(r+1)/r}\le\eps\le 1/20
 \]
 the memory is at least $c_r(n/\eps)^{1/(r+1)}$ bits.
\end{enumerate}
\end{theorem}

For $r\ge2$ part 3 holds down to $C_r''n^{-(r-1)/2}(\log(2n))^{(r+1)/2}$. The continuation in this version uses $O_r(m^2\log(2m))$ observations to select among $m$ bits.

For $r=1$ this gives square-root memory for a fixed ReLU network. A fixed architecture with tanh units and a sigmoid readout on compact boxes admits a cost polynomial in $\log((n+2)/\eps)$, even for any fixed number of real parameters. Section~\ref{s:analytic} gives the comparison. The lower bound is existential within each power family. Zero weights could make the prediction constant. The power hierarchy establishes that finite parameter count alone cannot control this memory. It does not characterize all models with a given degree of differentiability.

\subsection{Neighboring problems}

Andoni, Burns, Li, Mahabadi and Woodruff \cite{svm} obtain the square-root dependence for additive point estimation of a normalized one-dimensional hinge objective. At average tolerance of order $1/n$ this already suggests a $\sqrt n$ scale for total loss. Their adaptive hinge sketch already preserves parent summaries and creates empty children at a split. Li, Lin and Woodruff \cite[Theorems 1.4 and 1.6]{li} obtain the exponent $1/(r+1)$ for related planar power sketches and one-dimensional affine queries for odd $r$, up to logarithmic factors. For even $r$ the absolute power itself is a polynomial, whereas a one-sided power still has a knot. Higher-order approximation by splines, finite differences and communication reductions are classical ideas. We need a further argument because our query cannot ask for the loss at any parameter. It can only average through \eqref{e:query} after more likelihood factors have been multiplied in.

Huggins, Adams and Broderick \cite{pass} construct polynomial approximate sufficient statistics for generalized linear models. Bayesian coreset theory \cite{campbell} studies posterior approximation by weighted subsets. Here the summary is arbitrary, and only the predictive probability has to be accurate. Streaming memory for experts \cite{experts} typically concerns cumulative regret. Low regret gives no pointwise guarantee of the kind used below.

Recent work on transferring in-context state \cite{handover} studies the cost of committing to a summary before the future query is known. Computational work on Bayes-optimal in-context learning \cite{price} treats the cost of inference for task families with discrete descriptions and local dependencies. We ask for the worst-path bit cost of one pass for a fixed continuous model. Our construction even fixes the final input. The choice of which bit to read is made by the intervening observations. In particular a recurrent representation whose only retained information consists of $b$ bits per coordinate needs $\Omega_r(n^{1/(r+1)}/b)$ coordinates for the exhibited task. With logarithmic precision this is $\Omega(\sqrt n/\log n)$ for ReLU.

\smallhead{Proof outline.}
The upper bound splits a dyadic interval only when enough knots have accumulated to make the error there appreciable. To reverse this argument we use short splines to give each interval a separate likelihood change. We then concentrate the posterior on a selected interval and a common reference interval. This makes normalization preserve the information as a ratio of two masses.

\section{An adaptive record of the likelihood}\label{s:upper}

Allow one further query after the last label, so in this section increase the length budget $n$ by one. Fix the desired accuracy. Round $\eps$ down to a power of two, changing costs by at most a constant factor. Define
\[
 W=\max(1,\textstyle\sum_j|w_j|),\qquad
 \delta=\eps/128,\qquad
 L=\left\lceil r^{-1}\log_2(2nW/\delta)\right\rceil,\]
\[
 j_0=\left\lceil\frac{\log_2(JnW/\delta)}{r+1}\right\rceil,
 \qquad \tau_j=\frac{\delta}{8}2^{-\lfloor j/2\rfloor+\lfloor j_0/2\rfloor}\quad(j\ge j_0).
\]
We will store a piecewise polynomial $P_D$ such that $\nm{P_D-\log L_D}_\infty\le2\delta$. The polynomials need only be accurate on the intervals where they are used. Shared endpoints can be assigned to either interval by a consistent convention.

\subsection{A local approximation}

For one observation the log likelihood is $g_y(f_\theta(x))$, where $g_y(z)=yz-\log(1+e^z)$ has derivative bounded by one in magnitude. On any interval $I$ of length $h$, the only changes of polynomial branch are at knots $-x_j$ in its interior. If there are no such knots, the logit on $I$ is a rational polynomial of degree at most $r$. Otherwise discard just the terms with interior knots. The remaining polynomial $\widetilde f$ is bounded in modulus by $W$ and
\begin{equation}\label{e:knot}
 \sup_{\theta\in I}|g_y(f_\theta(x))-g_y(\widetilde f(\theta))|\le Wh^r .
\end{equation}
This bound follows by summing the absolute contributions of the omitted terms. For a knot at an endpoint either valid one-sided definition gives the correct endpoint value. When there are no interior knots there is no error in this step.

For either branch compute a dyadic polynomial approximating $g_y(\widetilde f)$ on $I$ within $\delta/n$. Its degree, coefficient bit lengths and construction time in bits are bounded by a polynomial in $\log((n+2)/\eps)$. To see this, approximate $\exp$ by its Taylor polynomial on $[-W,W]$ and $\log$ by its integrated geometric expansion on a fixed positive interval containing $1+\exp([-W,W])$ with slack. A degree proportional to $\log(n/\delta)$ suffices at each elementary step with fixed guard bits. Compose with the degree-$r$ polynomial in $\theta$. Rational powers, products and sums of a polynomial number of terms here have polynomial bit lengths, using a common denominator at each stage and the product bound on the absolute coefficient sum. Round coefficients to a common dyadic mesh with a guard of $\lceil\log_2(1+\text{degree})\rceil+O(1)$ bits. Since $|\theta|\le1$, the coefficient errors sum to at most the unused tolerance. This gives fixed word lengths for a run, with an additional $O(\log n)$ bits for exact accumulation.

\smallhead{Short records at deep nodes.}
Use the normalized coordinate $v=2(\theta-\theta_I)/h$ about the midpoint $\theta_I$. On a deep node the polynomial branch has bounded coefficients and $|\widetilde f(\theta)-\widetilde f(\theta_I)|\le C_r Wh$ on the real interval. The function $g_y$ is analytic on a fixed complex neighborhood of $[-W,W]$, since $1+e^z$ has no zeros in $|\operatorname{Im}z|<\pi$. Taylor expansion at the real midpoint logit through order $2r+2$ therefore has error $O_{r,W}(h^{2r+3})$. For $j\ge\lceil j_0/2\rceil$ this is at most $\delta/(2n)$ for sufficiently large $n/\delta$. Bounded smaller budgets can use the general approximation. Composition gives fixed degree in $v$. The fixed number of Taylor coefficients can be computed to $O(\log(n/\delta))$ bits by the same elementary series and differentiation of the sigmoid. Each accumulated coefficient then needs only $O(\log(n/\delta))$ bits. At shallower nodes the general approximation uses polynomially many logarithmic bits, but there are only $O(2^{j_0/2})$ such nodes. Their total cost is absorbed by $O(2^{j_0}\log(n/\delta))$. Node addresses and counts fit the same bound.

\subsection{Paying for knots once at each depth}

Use a binary dyadic tree rooted at $[0,1]$ with maximum depth $L$. Every created node stores a polynomial accumulator initially zero. Each unsplit node at depth $j<L$ also stores the number of previous observations with an interior knot there that it has approximated by omission. Its allowance is
\[
 k_j=0\quad(j<j_0),\qquad k_j=\left\lfloor \tau_j\,2^{rj}/W\right\rfloor\quad(j\ge j_0),
\]
possibly zero. Route each observation from the root by the following rule.
\begin{enumerate}
 \item At any node with no interior knot of this row, add its smooth approximation to the accumulator and stop on that node. This rule also applies at split nodes.
 \item At depth $L$ add the approximation with interior knots omitted and stop.
 \item At an unsplit shallower node with an interior knot and remaining allowance, use \eqref{e:knot}, add the approximation and increment its count.
 \item Otherwise create two empty children if necessary, leaving every old contribution at the parent. Pass the complete row to each child.
\end{enumerate}

\begin{lemma}[No replay]\label{l:tree}
For each parameter value the sum of the accumulators on its current path differs from the cumulative log likelihood by at most $2\delta$. At every prefix the number of nodes is at most $C(1+(JnW/\delta)^{1/(r+1)})$.
\end{lemma}
\begin{proof}
Every row contributes exactly once at a given point, because descending into both children partitions that node's domain. Splitting retains earlier contributions on the path. Thus the elementary polynomial errors total at most $\delta$. At depths below $j_0$ no omission occurs. At $j_0\le j<L$ the omission cost on the path is at most $k_j W 2^{-rj}\le\tau_j$. The remaining depth $L$ costs at most $nW 2^{-rL}\le\delta/2$.

The total omission cost is therefore at most $\sum_{j\ge j_0}\tau_j+\delta/2\le\delta$.

Each split at depth $j\ge j_0$ requires at least $k_j+1>\tau_j 2^{rj}/W$ visits containing a knot. One row has at most $J$ such incidences at that depth, since the node interiors are disjoint. The number of splits at depth $j$ is at most
\[
 JnW\,2^{-rj}/\tau_j\le 16\,2^{j_0}2^{-(r-1/2)(j-j_0)}.
\]
Sum this geometric bound and use at most $2^j$ splits at each shallower depth. The total number of nodes is one plus twice the number of splits.
\end{proof}

\subsection{Evaluating the forecast in the same space}

For clarity we give the one-dimensional numerical argument. It avoids a dimension-dependent integral oracle. We use univariate real-root isolation by Sturm sequences. Only polynomial graphs with rational coefficients are needed.

\begin{lemma}[A one-dimensional integral]\label{l:int}
For a rational polynomial $P$ given densely on a rational interval $I\subseteq[0,1]$ of positive length, one can compute
$\log\int_I e^{P(u)}\,\ud u$ to absolute error $2^{-B}$ in polynomial bit time in $B$ and the input length.
\end{lemma}
\begin{proof}
Rescale to $[0,1]$ and add the log interval length at the end. An integer $H\ge2$ bounding $|P|$ and $|P'|$ has polynomial bit length by coefficient summation. Find an upper bound $c$ on the maximum within one by bisection and testing the sign of $P-c$ between its isolated roots. Near a maximizer there is a one-sided segment of length $1/H$ where $P-c\ge-2$. Thus the scaled integral is at least $e^{-2}/H$.

Put $T=B+\lceil\log_2 H\rceil+12$. Discard $P-c<-T$, and elsewhere replace $e^{P-c}$ by its degree-$(6T-1)$ Taylor polynomial in $P-c$ about zero. The uniform error is at most $2^{-T}$ by $T^{6T}/(6T)!\le(e/6)^{6T}$ and the discarded tail. Integrate the resulting rational polynomial on the superlevel intervals. Their endpoints are rational or real roots of $P-c+T$. The identically zero case uses the whole unit interval. Otherwise isolate the distinct roots of the square-free part using Sturm counts, and test the sign at rational points between consecutive roots. Include the two endpoints of the unit interval and handle rational roots at subdivision points explicitly. Refine each endpoint until the sum of the evaluation errors is at most $2^{-T}$, using the supremum bound from the absolute coefficient sum of the integrand as a Lipschitz bound for its antiderivative. These operations have polynomial bit cost. Indeed, after clearing denominators the square-free part and signed subresultant sequence have polynomial coefficient bit lengths by determinant bounds. The nonzero integer discriminant and the root bound give separation at least $2^{-\operatorname{poly}(D,H_1)}$ for degree $D$ and coefficient bit length $H_1$: bound all but the closest pair in the discriminant product by twice the root bound. Include the factors for the two rational endpoints before taking the square-free part. Bisection retains only intervals with roots, at most $D+2$ at each level. All expanded degrees and coefficient lengths are polynomial. The mass lower bound makes the resulting log error less than $2^{-B-2}$. Logarithms of positive rationals can be evaluated by power-of-two scaling into $[1,2]$ and the series for $2\operatorname{arctanh}((x-1)/(x+1))$. Adding the center and log length with guard bits proves the claim.
\end{proof}

At a query, simulate the two possible updates, using the same routing for the two labels. Compute the log integral of each candidate accumulated potential to error $\delta/n$, then normalize the two masses and return the probability of one. Commit the update corresponding to the label observed. A query without a label can be answered without changing the stored state.

For either candidate, sum the polynomial accumulators on each leaf path. Apply Lemma~\ref{l:int} to each leaf to log accuracy $\delta/(4n)$. Errors in individual log terms bounded by $\beta$ change a log sum by at most $\beta$, by multiplicative comparison. For the numerical sum of $M$ masses, subtract the largest approximate log mass before exponentiating. The scaled sum is at least one. Discard terms below $\delta/(16nM)$ using a conservative integer threshold on the negative log and approximate the remaining exponentials to absolute tolerance $\delta/(16nM)$. These arguments have size $O(\log(nM/\delta))$. Taylor expansion with a linear multiple of that many terms, dyadic summation and a logarithm with guard bits give the claimed tolerance. Two traversals suffice. The same bit budget allows rounding the normalized prediction to a dyadic with error at most $\delta/n$ in both label log probabilities, since all local logits stay bounded by $W$.

Each true updated log evidence is approximated to within $2\delta+\delta/n$ by Lemma~\ref{l:tree} and the integration bound. The logistic of their difference is the desired forecast. Taking the logistic and rounding therefore produces absolute error below $\eps$. The work per node is polylogarithmic, including conversion of the midpoint polynomials to a common leaf coordinate. Two traversals with a path stack of polylogarithmic size suffice. The retained-state estimate above proves part 1 of Theorem~\ref{t:main}.

\begin{corollary}[A pathwise code]\label{c:code}
The same normalized predictions approximate the cumulative Bayesian log loss to absolute error $\eps$ at every prefix. Conversely, estimating only the final log evidence to absolute error $\eps$ on every stream with success probability $2/3$ has the memory lower bound of Theorem~\ref{t:main} in the same range of tolerances.
\end{corollary}
\begin{proof}
Write $Z_D=\int e^{P_D}$. At a point $\theta$ the two candidate polynomial increments approximate log probabilities of the \emph{same} truncated logit $\widetilde f$, to within $\delta/n$. The possibly larger knot error is immaterial to this identity. Hence the sum of the two candidate $Z$ values divided by $Z_D$ is between $e^{-\delta/n}$ and $e^{\delta/n}$. Each realized log prediction is within $4\delta/n$ of the log ratio of updated to old $Z$, allowing for integration, normalization and rounding. These log ratios telescope from $Z_\varnothing=1$. At each horizon the resulting log evidence differs from the true one by at most $2\delta$ by Lemma~\ref{l:tree}. Thus the total absolute error is at most $6\delta$.

For the converse run a constant number of independent copies of the estimator to bring the median failure probability below $1/6$. At the final query extend the retained states separately by label zero and one. Both estimates are accurate with probability at least $2/3$. The difference of log evidences equals the log odds, so the logistic derivative bound $1/4$ gives error at most $\eps/2$ in probability, leaving room for numerical rounding. This recovers the prediction task with a constant factor in space. The extra observation changes the length by just one.
\end{proof}

\smallhead{No supplied horizon.}
One can allocate successive trees to epochs of capacities $2^k$, $k\ge0$, with separate tolerances $\eps/[2(k+1)^2]$, rounded down to dyadics. Keep completed trees unchanged. On a query refine their partitions by taking the union of the split points and sum the appropriate path polynomials. The number of refined intervals is at most the sum of the separate leaf counts. There is no reset of the cumulative potential. Earlier polynomial coefficients keep their original precision. On each row use the current epoch's precision for both complete candidate integrals. The two error sums in Corollary~\ref{c:code} are bounded by summing the epoch budgets. Geometric growth gives the same space and time powers up to logarithmic factors, charging input bit lengths when read.

\section{Reading one bit with a posterior}\label{s:lower}

We construct one model for each $r$. Write $d=r+1$. For $v\in\R$ let
\[
 B(v)=\sum_{j=0}^{d}(-1)^j \binom{d}{j}(v-j)_+^r,\qquad
 M=B(d/2),\qquad b(v)=B(v)/M .
\]
The ratio $B/r!$ is the density of a sum of $d$ independent uniform $[0,1]$ variables. Indeed, inclusion-exclusion on the simplex cut by upper coordinate bounds gives the distribution function, and differentiation gives the formula. It is supported on $[0,d]$ and is symmetric and unimodal about $d/2$. For the latter, convolving a symmetric function decreasing away from its center with a unit box preserves this property by the moving-interval integral. Hence $M$ is positive rational and $0\le b\le1$. Every intermediate density is bounded by one, and the final density is 1-Lipschitz because its derivative almost everywhere is the difference of two values of the preceding density. Its maximum is at least $1/d$ by support length. Therefore
\begin{equation}\label{e:core}
 |v-d/2|\le 1/(4d)\quad\Longrightarrow\quad b(v)\ge3/4 .
\end{equation}

\subsection{All observations use one fixed network}

Let $m\ge1$ be a number of bits, set $h=1/(4dm)$, $t=h^r$, and use intervals of length $dh$ starting at
\[
 a_*=0,\qquad a_i=1/2+i/(2m),\quad i=0,\ldots,m-1.
\]
The intervals are disjoint. The first is the reference. To realize the function
$U_a(\theta)=t b((\theta-a)/h)$, take $r+2$ terms of \eqref{e:model} with fixed weights $(-1)^j\binom{d}{j}/M$ and input shifts $-a-jh$. Take two identical blocks, so two such functions can be added by one row. Every unused shift is $-1$, which contributes zero over $[0,1]$.

Use a third block of $r+1$ terms with weights $(4r)^r(-1)^j\binom{r}{j}/r!$. The final query uses only this block, with shifts $-1/4-j/(4r)$, to produce the logit
\begin{equation}\label{e:step}
 S(\theta)=\frac1{r!}\sum_{j=0}^{r}(-1)^j\binom{r}{j}
             (4r(\theta-1/4)-j)_+^r .
\end{equation}
This is the distribution function of the sum of $r$ uniforms at $4r(\theta-1/4)$. It is zero on the reference interval, one on every data interval, and in $[0,1]$ everywhere. These blocks give $J=3r+5$ with fixed rational weights. Their absolute sum is $2^{d+1}/M+(8r)^r/r!$, where $M\ge r!/d$. In particular the query block alone has size of order $(8e)^r/\sqrt r$ by Stirling's formula. The constants here are for fixed $r$. All inputs have coordinates in $[-1,0]$ with $O_r(\log(2m))$ bits. Neither $m$ nor a later choice of index enters the weights or final query.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=10.6cm,y=1.18cm,font=\small]
\fill[pine!8] (0,0) rectangle (.0625,2.65);
\fill[clay!10] (.75,0) rectangle (.8125,2.65);
\foreach \y in {0,1,2} {\draw[gray!70] (0,\y)--(1,\y);}
\draw[thick,navy] (0,2)--(.5,2)--(.53125,2.44)--(.5625,2)--(.75,2)--(.78125,2.44)--(.8125,2)--(.875,2)--(.90625,2.44)--(.9375,2)--(1,2);
\draw[thick,pine] (0,1)--(.03125,1.44)--(.0625,1)--(.75,1);
\draw[thick,clay] (.75,1)--(.78125,1.44)--(.8125,1)--(1,1);
\draw[thick,navy] (0,0)--(.25,0)--(.5,.44)--(1,.44);
\node[anchor=east] at (-.015,2.18) {stored bits};
\node[anchor=east] at (-.015,1.18) {continuation};
\node[anchor=east] at (-.015,.18) {query};
\node[anchor=west,pine] at (0,2.83) {reference};
\node[clay] at (.78,2.83) {selected};
\foreach \x/\v in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/1} {\node[below] at (\x,-.035) {$\v$};}
\node[right] at (1.02,0) {$\theta$};
\end{tikzpicture}
\caption{The case $r=1$, $m=4$, with bits $(1,0,1,1)$ and index $2$. The top row superposes the four successive prefix logits. The continuation gives identical bumps to two intervals. The fixed query distinguishes them. Heights are rescaled separately for visibility.}
\label{fig:two}
\end{figure}

\subsection{Equal evidence in two regions}

For the narrow construction take $1/m\le\alpha\le1$ define the repetition counts
\begin{equation}\label{e:times}
 P=\lceil16\alpha/t\rceil,\qquad
 C_r=256+32\lceil\log_2 d\rceil,\qquad
 R=C_r t^{-1}\lceil\log_2(2m)\rceil .
\end{equation}
All labels are one. For each bit $b_i'\in\{0,1\}$ present $P$ copies of logit $U_{a_i}$ if the bit is one and of the zero logit otherwise. After this prefix the index $i$ becomes available to the data source. Present $R$ copies of the logit $U_{a_i}+U_{a_*}$ and ask for the forecast at \eqref{e:step}. Figure~\ref{fig:two} shows the construction.

Remove the common likelihood factor $1/2$ per label. The log gain from logit $z$ is
\[
 \ell(z)=\log(2\sig(z))=z/2-\log\cosh(z/2).
\]
For $0\le z\le t\le1/8$, integration of $\tanh u\le u$ for $u\ge0$ gives
\begin{equation}\label{e:gain}
 31z/64\le z/2-z^2/8\le\ell(z)\le z/2 .
\end{equation}
At every point of the parameter interval the entire prefix gain is between zero and $Pt/2\le8+1/16$, by disjoint support.

\begin{lemma}[A uniform gap]\label{l:gap}
For any other bits, the lowest possible forecast with the selected bit one exceeds the highest possible forecast with it zero by more than $0.11\alpha$. For $\alpha=1$ the forecasts with bit zero are below $0.616$, and those with bit one exceed $0.726$.
\end{lemma}
\begin{proof}
Keep only the two translated high regions where the corresponding bump has $b\ge1/2$. Outside their union the total unnormalized mass is at most $\exp(8+1/16+Rt/4)$. Inside, the two cores from \eqref{e:core} have combined length at least $h/d$, and there the gain from the continuation is at least $93Rt/256$. The posterior probability omitted is therefore at most
\begin{align*}
 \rho&=4d^2m\exp(8+1/16-29Rt/256)\\
 &\le 4e^{8+1/16}2^{-29} d^{-13/8}m^{-28}
 <10^{-5}/m .
\end{align*}
Here $Rt\ge C_r\log(2m)$, where the logarithm without subscript is natural. This bound also allows the rounded natural-log schedule $R=\lceil C_r t^{-1}\log(2m)\rceil$ used in the diagnostics.

With bit zero the two retained regions have exactly equal mass by translation. With bit one, pairing corresponding points shows that the selected region has at least $\exp(31\alpha/8)$ times the reference mass, by \eqref{e:gain}. Write $q=\sig(1)-1/2$. Conditioning on the retained regions, the prediction is $1/2+q/2$ for bit zero and at least $1/2+q\sig(31\alpha/8)$ for bit one. Removing this conditioning costs at most $\rho$ for each probability. Concavity of $\sig$ on $[0,\infty)$ and $\alpha\ge1/m$ imply that the gap is at least
\[
 \alpha\{q(\sig(31/8)-1/2)-2\cdot10^{-5}\}>0.11\alpha.
\]
Substitution gives the two separate inequalities at $\alpha=1$.
\end{proof}

\subsection{From the gap to a bit count}

Take independent fair bits $X_0,\ldots,X_{m-1}$. Let $A$ be the state after the prefix, with public coins $U$ independent of the bits. We may include the full random tape among the coins, charging all data-dependent positions or control information to the state. For each index a decoder given $A,U$ runs the corresponding continuation and thresholds the final probability at the midpoint of the two guaranteed ranges. At accuracy $\alpha/20$ its error is at most $1/3$. For $\alpha=1$ the threshold $0.67$ suffices.

This is the classical one-way indexing argument. In bits, conditional entropy satisfies $H(X_i\mid A,U)\le H_2(1/3)$, since the bit is determined by the decoder output and the binary error indicator. Here $H_2$ is the binary entropy function. Subadditivity now gives
\[
 s\ge I(X;A\mid U)\ge m(1-H_2(1/3)).
\]
Only the guarantee on each individual query was used. A single random state need not work for all continuations simultaneously.

With $\alpha=1$ the labeled length $mP+R$ is $\Theta_r(m^{r+1})$. For any sufficiently large prescribed horizon take $m=\lfloor c n^{1/(r+1)}\rfloor$ for small enough fixed $c>0$, and pad with zero-logit rows, whose likelihood is constant. This proves part 2. More generally choose $\alpha=20\eps$ and
\[
 m=\left\lfloor c(n/\alpha)^{1/(r+1)}\right\rfloor .
\]
When $\alpha m\ge\log(2m)$ and $m\ge2$ the construction uses $O_r(\alpha m^{r+1})$ labels including the rounding and continuation. Choose $c$ sufficiently small to fit this bound. The stated lower restriction on $\eps$ with a sufficiently large $C_r'$ ensures $\alpha m\ge\log(2m)$, since $\alpha m$ is then at least a fixed multiple of $(n\alpha^r)^{1/(r+1)}$ and $\log(2m)=O_r(\log(2n))$. These choices also ensure $1/m\le\alpha$. Padding proves part 3. This completes Theorem~\ref{t:main}.

\subsection{A shorter continuation for $r\ge2$}
Keep the prefix encoding rule, network and query. Set $H=1/(16d)$ and center two bumps of width parameter $H$ at $c_j=a_j+dh/2$ for $j=i,*$. Use reference start $1/8$ and data starts $9/16+j/(4m)$ instead of the original starts. The intervals still have disjoint interiors, lie on the correct sides of the query step and keep the same length. The two larger bumps have disjoint supports inside the cube. Their sum is realized by the same two blocks, using starts $c_j-dH/2$ and spacing $H$.

Write $F_d=B/r!$. For $d\ge3$, $F_d''(d/2)=2[F_{d-2}((d-2)/2+1)-F_{d-2}((d-2)/2)]<0$ by differentiating the two box convolutions. The strict inequality follows from strict decrease away from the center in the interior for order two and higher, by induction using the difference of the two shifted densities. For order one the shifted point is outside the box. The second derivative is continuous near the center. Thus the continuation gain
\[
 G(u)=\ell\big(H^r b(d/2+u/H)\big)
\]
has a unique maximum at zero and satisfies $a u^2\le G(0)-G(u)\le A u^2$ near zero for positive constants depending only on $r$. By compactness the lower estimate extends to $|u|\le1$ with a smaller $a$.

Take $s=h/(4d)$ and $\gamma=\min(1,\sqrt{a/(2A)})$. Retain the two intervals of radius $s$ about the selected centers, where the prefix bumps have height at least $3t/4$. Outside them the continuation gain per row is at most $G(0)-as^2$. On the two cores of radius $\gamma s$ it is at least $G(0)-as^2/2$ for large enough $m$. The omitted probability is bounded by
\[
 (4\gamma s)^{-1}\exp(8+1/16-Ras^2/2).
\]
Taking $R=\lceil C_r^*m^2\log(2m)\rceil$ with sufficiently large $C_r^*$ makes this below $10^{-5}/m$. Translation and the prefix gain comparison now give the same forecast and evidence gaps as before.

With $m=\lfloor c(n/\alpha)^{1/(r+1)}\rfloor$ and $\alpha=20\eps$, the new tolerance restriction ensures $m^2\log(2m)\le C n$ with an arbitrarily small fixed $C$ by increasing $C_r''$. It also ensures $\alpha m^r\ge1$ for large $n$, so rounding the prefix counts is harmless. The omitted probability need only be below $10^{-5}\alpha$ here. If $\alpha<1/m$, increase $C_r^*$ so the omitted bound is below $10^{-5}m^{-r}$, using $\alpha m^r\ge1$. The same proof works with this smaller remainder, and the prefix count and gain calculation require only $0<\alpha\le1$. Padding gives the claimed extension.

\smallhead{Evidence on all-one streams.}
In fact the evidence lower bound also uses only labels equal to one, without making the two hypothetical extensions in Corollary~\ref{c:code}. In the scaled likelihood of Lemma~\ref{l:gap}, let $A$ be the reference high-region mass, common to every bit string. With bit zero the total mass is at most $2A/(1-\rho)$. With bit one it is at least $A(1+e^{31\alpha/8})$. The log gap is at least
\[
 31\alpha/16+\log(1-\rho)>1.93\alpha
\]
by the arithmetic-geometric mean bound. Restoring common factors does not affect the gap. Thus estimating the final log evidence alone also decodes the bit. The argument uses only disjoint ranges of real numbers, so the decoder may fix a separating rational threshold in advance.

\section{What changes for an analytic network?}\label{s:analytic}

Replace the activation in \eqref{e:model} by tanh, with the same prior, readout and input box. This keeps the number and location of the unknown parameters fixed.

\begin{proposition}\label{p:smooth}
For the tanh model, streaming time and space per row are polynomial in $\log((n+2)/\eps)$. This applies both to absolute forecast error and to absolute discrepancy in cumulative log loss from Bayes.
\end{proposition}
\begin{proof}
On $[-1,1]$, approximate $\tanh z=(e^{2z}-1)/(e^{2z}+1)$ by a polynomial of degree polynomial in the number of requested bits. Taylor expansion of the exponential and geometric expansion of the reciprocal on a fixed positive interval suffice. Approximate the outer log probabilities as in Section~\ref{s:upper}. Since the readout is fixed and $g_y$ has derivative bounded by one, a fixed number of guard bits suffices to give uniform error $\delta/n$ with $\delta=\eps/128$. A fixed number of compositions of these polynomials has polylogarithmic degree and coefficient bit lengths by the same common-denominator estimate. Sum all dyadic coefficients exactly, with logarithmic headroom for $n$ additions. This is the tree algorithm with one interval and no knot error. Lemma~\ref{l:int} and the argument of Corollary~\ref{c:code} give both assertions.
\end{proof}

The same polynomial construction applies to an arbitrary fixed finite tanh network with affine layers, rational fixed coefficients, bounded rational parameter boxes, uniform prior and bounded inputs. For a fixed parameter dimension one can then use the multivariate log-integration theorem of the companion manuscript \cite{ag}. This extension uses the uniform dependence on polynomial degree and bit size in that theorem. The scalar comparison uses only the univariate calculation above.

\section{Checks and limitations}

\smallhead{Two calculations of the final probability.}
The numerical checks concern the original narrow continuation and tree schedule. We used two numerical routes for the design in Section~\ref{s:lower}. The first constructs every input using rational shifts, expands active powers exactly about each knot interval's midpoint and applies 192-node Gauss--Legendre integration per interval. The second uses cardinal splines, the integrated spline for the query and the total mass in each interval type. For the second calculation the number of active nonselected bits suffices. Each such bit adds weight at final probability $\sig(1)$, the largest possible value. Hence the largest bit-zero prediction uses every nonselected bit and the smallest bit-one prediction uses none. Repetitions are accounted for by exact integer multiplicities before floating evaluation.

\begin{center}
\begin{tabular}{lr}
\toprule
Diagnostic & Result\\
\midrule
Small bit strings and index choices, including both schedules & 2580\\
Maximum absolute disagreement of the two routes & $3.34\cdot10^{-16}$ or less\\
Larger grid, number of settings & 144\\
Largest observed bit-zero prediction & $0.615530$ or less\\
Smallest observed bit-one prediction & $0.730951$ or more\\
Smallest observed gap & $0.115421$ or more\\
\bottomrule
\end{tabular}
\end{center}

The cross-check used $r\in\{1,2,3,4,6\}$ and $1\le m\le5$ with $\alpha=1$, across both the integer and natural-log schedules. The larger grid used eight powers through 16, nine bit counts through $2^{30}$ and both schedules. It evaluated the reduced integrals with 80 and 144 nodes on refined panels. It would be infeasible to materialize some of the corresponding streams. The error bounds in Lemma~\ref{l:gap} are analytical. Floating agreement is a check on the construction only.

\smallhead{An unsuccessful continuation.}
Replacing $C_r$ by one in the natural-log schedule can allow evidence away from the selected regions to dominate. For $r=4,m=2^{30}$ the largest observed zero-bit probability was about $0.73017$, while the smallest one-bit probability was about $0.64520$. The order reversed. This control tests the need to suppress all the other regions. It does not show that the constant in \eqref{e:times} is necessary.

\smallhead{Testing the summary.}
A separate diagnostic exercised the tree on 32 length-48 cases with moving, repeated, nearly coincident and boundary knots. It used two depth allocations, three signed terms, a test tolerance of $1/8$ and a dyadic coefficient grid of spacing $2^{-44}$. Some tests used an enlarged input box with weights rescaled to bound the logits. Every final path had exactly 48 contributions. Against direct floating quadrature, the maximum observed log forecast error was below $1.61\cdot10^{-7}$ and the maximum observed cumulative log discrepancy was below $3.30\cdot10^{-7}$. These checks use a Taylor expansion for bounded logits and numerical integration in place of the certified general algorithm. The tests include very fine trees relative to the number of observations, so they give no evidence of a practical compression advantage at this scale.

\smallhead{What the state lower bound means.}
The adversarial streams can have tiny marginal probability. A learner scored in expectation over data generated by the model might be able to discard the information exhibited here. The lower bound also permits extremely long continuations. The evidence result concerns two-sided accuracy relative to the exact Bayesian evidence. A one-sided regret comparison with the best fixed network is a different requirement. Finally, the cost of a state in bits cannot be converted into a number of real-valued activations without specifying a representation or a noise model. With $b$-bit states per coordinate the bound divides by $b$.

The retained state still has a logarithmic overhead. The shortest possible continuation and the cost of evaluation remain open. A more general classification would have to account for which parameter regions the available observations can isolate, as well as the local smoothness of the log likelihood.

\end{document}